\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={A sharp streaming bound for packing vector blocks},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05B35, 68W27, 90C27},
  pdfkeywords={modular flats, matroid intersection, linear matroid parity, semi-streaming algorithms, submodular maximization, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{coin_vectors}{1024}{%
  \ifstrequal{#1}{extra_slot_hits}{10}{%
  \ifstrequal{#1}{f2_planes}{7}{%
  \ifstrequal{#1}{f2_triple_restrictions}{28{,}168}{%
  \ifstrequal{#1}{f2_triple_streams}{9261}{%
  \ifstrequal{#1}{fig1b_l1_k2}{12.5}{%
  \ifstrequal{#1}{fig1b_l1_k3}{18.75}{%
  \ifstrequal{#1}{fig1b_l1_k4}{25}{%
  \ifstrequal{#1}{gjs_l1_guarded}{13/10}{%
  \ifstrequal{#1}{gjs_l1_naive}{1/2}{%
  \ifstrequal{#1}{gjs_l1_opt}{7/5}{%
  \ifstrequal{#1}{gjs_p21_gain}{9}{%
  \ifstrequal{#1}{gjs_p21_guarded}{11}{%
  \ifstrequal{#1}{loss_l1_exact}{20000/20001}{%
  \ifstrequal{#1}{loss_l1_pct}{99.995}{%
  \ifstrequal{#1}{loss_l6_pct}{99.970}{%
  \ifstrequal{#1}{param_k2e10_L}{152}{%
  \ifstrequal{#1}{param_k2e10_alpha}{41/40}{%
  \ifstrequal{#1}{param_k2e10_ratio}{2.0993}{%
  \ifstrequal{#1}{param_k2e50_L}{20}{%
  \ifstrequal{#1}{param_k2e50_alpha}{9/8}{%
  \ifstrequal{#1}{param_k2e50_ratio}{2.4858}{%
  \ifstrequal{#1}{param_k3e10_L}{250}{%
  \ifstrequal{#1}{param_k3e10_alpha}{61/60}{%
  \ifstrequal{#1}{param_k3e10_ratio}{3.0998}{%
  \ifstrequal{#1}{param_k3e50_L}{33}{%
  \ifstrequal{#1}{param_k3e50_alpha}{13/12}{%
  \ifstrequal{#1}{param_k3e50_ratio}{3.4994}{%
  \ifstrequal{#1}{param_k4e10_L}{355}{%
  \ifstrequal{#1}{param_k4e10_alpha}{81/80}{%
  \ifstrequal{#1}{param_k4e10_ratio}{4.0999}{%
  \ifstrequal{#1}{param_k4e50_L}{48}{%
  \ifstrequal{#1}{param_k4e50_alpha}{17/16}{%
  \ifstrequal{#1}{param_k4e50_ratio}{4.4949}{%
  \ifstrequal{#1}{probe_evictions}{1}{%
  \ifstrequal{#1}{probe_extra_slots}{1}{%
  \ifstrequal{#1}{random_evictions}{61}{%
  \ifstrequal{#1}{random_extra_slots}{3}{%
  \ifstrequal{#1}{random_restrictions}{10{,}080}{%
  \ifstrequal{#1}{random_runs}{720}{%
  \ifstrequal{#1}{random_streams}{360}{%
  \ifstrequal{#1}{rank1_evictions}{6}{%
  \ifstrequal{#1}{rank1_extra_slots}{6}{%
  \ifstrequal{#1}{submod_evictions}{1}{%
  \ifstrequal{#1}{submod_gen_k1}{5.829}{%
  \ifstrequal{#1}{submod_gen_k2}{7.465}{%
  \ifstrequal{#1}{submod_gen_k4}{10.473}{%
  \ifstrequal{#1}{submod_instances}{32}{%
  \ifstrequal{#1}{submod_mono_k2}{5.829}{%
  \ifstrequal{#1}{submod_mono_k3}{7.465}{%
  \ifstrequal{#1}{submod_runs}{1056}{%
  \ifstrequal{#1}{total_evictions}{69}{%
  \ifstrequal{#1}{total_restrictions}{38{,}248}{%
  \ifstrequal{#1}{total_runs}{11{,}048}{%
  \ifstrequal{#1}{u34_fail}{42}{%
  \ifstrequal{#1}{u34_ok}{849}{%
  \ifstrequal{#1}{u34_total}{891}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{coin_vectors}{one thousand twenty-four}{%
  \ifstrequal{#1}{extra_slot_hits}{ten}{%
  \ifstrequal{#1}{f2_planes}{seven}{%
  \ifstrequal{#1}{f2_triple_restrictions}{twenty-eight thousand one hundred sixty-eight}{%
  \ifstrequal{#1}{f2_triple_streams}{nine thousand two hundred sixty-one}{%
  \ifstrequal{#1}{gjs_p21_gain}{nine}{%
  \ifstrequal{#1}{gjs_p21_guarded}{eleven}{%
  \ifstrequal{#1}{param_k2e10_L}{one hundred fifty-two}{%
  \ifstrequal{#1}{param_k2e50_L}{twenty}{%
  \ifstrequal{#1}{param_k3e10_L}{two hundred fifty}{%
  \ifstrequal{#1}{param_k3e50_L}{thirty-three}{%
  \ifstrequal{#1}{param_k4e10_L}{three hundred fifty-five}{%
  \ifstrequal{#1}{param_k4e50_L}{forty-eight}{%
  \ifstrequal{#1}{probe_evictions}{one}{%
  \ifstrequal{#1}{probe_extra_slots}{one}{%
  \ifstrequal{#1}{random_evictions}{sixty-one}{%
  \ifstrequal{#1}{random_extra_slots}{three}{%
  \ifstrequal{#1}{random_restrictions}{ten thousand eighty}{%
  \ifstrequal{#1}{random_runs}{seven hundred twenty}{%
  \ifstrequal{#1}{random_streams}{three hundred sixty}{%
  \ifstrequal{#1}{rank1_evictions}{six}{%
  \ifstrequal{#1}{rank1_extra_slots}{six}{%
  \ifstrequal{#1}{submod_evictions}{one}{%
  \ifstrequal{#1}{submod_instances}{thirty-two}{%
  \ifstrequal{#1}{submod_runs}{one thousand fifty-six}{%
  \ifstrequal{#1}{total_evictions}{sixty-nine}{%
  \ifstrequal{#1}{total_restrictions}{thirty-eight thousand two hundred forty-eight}{%
  \ifstrequal{#1}{total_runs}{eleven thousand forty-eight}{%
  \ifstrequal{#1}{u34_fail}{forty-two}{%
  \ifstrequal{#1}{u34_ok}{eight hundred forty-nine}{%
  \ifstrequal{#1}{u34_total}{eight hundred ninety-one}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[A sharp streaming bound for packing vector blocks]{A sharp streaming bound for packing vector blocks}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $10$ of $10$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/arxiv-2102-04348-semi-streaming-algorithms-for-s-synthesis}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Blocks $B_i$ with $1\le\rho(B_i)\le k$ stream through a rank-$r$ matroid. Admitted blocks gain $g_e$ (weight minus rank-drop price); $W=\sum\rho(B_e)\,g_e$. On any subsequence $R$ of a valid admission history, a label-guarded reverse scan finds a packing $T$ with $w(T)\ge\sum_{e\in R}g_e$. Locally modular unpruned runs at $\alpha\ge 1$ bound the fractional optimum by $\alpha W\le\alpha k\,w(T)$. Pruning them with $\alpha>1$ and $L\ge 1$ keeps at most $rL$ records, loses at most $\alpha^{-L}W$ (sharp for weights $\beta^m$ as $\beta\downarrow\alpha$), giving factor $\alpha k/(1-\alpha^{-L})$. Modular flats give sharp factor $k$ at $\alpha=1$. Linear matroid parity examples with internally independent groups exhibit gap $k$ for all $k,\alpha\ge 1$. Direct sums reproduce the saved stack of Garg--Jordan--Svensson Algorithm~2, so the scan proves Conjecture~23 for $k\ge 1$ loop-free matroids. Adapted-basis pricing characterizes local modularity. Locally modular live-stack marginal runs with $\alpha>1$ approximate fixed normalized nonnegative submodular objectives: deterministically if monotone, else in expectation under causal independent Bernoulli sampling at $p=1/(1+\alpha k)$ on fixed streams. Lean~4 proves ten core and ten supporting results. Page and archive: \url{https://mathdiscoveries.org/results/arxiv-2102-04348-semi-streaming-algorithms-for-s-synthesis}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Paz and Schwartzman~\cite{paz2017} gave a one-pass semi-streaming local-ratio stack for $(2+\varepsilon)$-approximate weighted matching. For two matroids, Garg, Jordan, and Svensson~\cite{garg2021} (GJS) save each item whose weight exceeds the sum of its span thresholds, then extract a maximum-weight common independent subset (Algorithm~2). Pruning gives $2+\varepsilon$ (Algorithm~3). GJS~\cite[Theorem~19]{garg2021} extend to submodular matroid intersection using the marginal weights and sampling of Levin and Wajc~\cite{levin2021} for matching. Naive reverse greedy admits no constant factor~\cite[Lemma~1]{garg2021}, and matroid kernels fail for three matroids~\cite[Proposition~21]{garg2021}. Yet GJS conjectured that the Algorithm~2 stack contains a $k$-approximation for every $k$ (Conjecture~23~\cite[Section~6, p.~18]{garg2021}).

We read an adversarial stream once. After each step the pruned algorithm holds at most $rL$ records with $L$ depending only on $k,\varepsilon$ (Corollary~\ref{cor:eps-params}). The fractional flat optimum $P$ (Section~\ref{sec:setup-overview}) bounds every integral packing by Proposition~\ref{prop:frac-feas}. With this order and memory linear in rank, Ashwinkumar~\cite[Theorem~1]{ashwinkumar2010} obtained $2(k+\sqrt{k(k-1)})-1$ against the best common independent set for linear weights on $k$ matroids. Ashwinkumar's matching lower bound~\cite[Section~4]{ashwinkumar2010} assumes deterministic algorithms storing only a feasible solution. Our stack can be infeasible. Chakrabarti and Kale~\cite[Theorem~3]{chakrabarti2015} credit this factor and give factor $4k$ for nonnegative monotone submodular $f$ with $f(\emptyset)=0$. Huang and Sellier treat submodular $b$-matching~\cite[Theorem~2]{huang2024} and prove Conjecture~23 for $k-1$ partition matroids and one arbitrary matroid~\cite[Theorems~3 and~30, Remark~31]{huang2024}. Related methods include local-ratio stacks for $d$-uniform hypergraph matching~\cite{reinstaedtler2025} and the reachable kernels of Huang, Kakimura, Kobayashi, and Terao~\cite{huang2026} for intersecting one arbitrary and $d-1$ structured matroids.

Feldman, Norouzi-Fard, Svensson, and Zenklusen~\cite[Theorem~1.3]{feldman2022} achieve $2+O(\varepsilon)$ for nonnegative submodular objectives under $k\ge2$ matroids, $\varepsilon\in(0,1/7)$. For $k\ge3$ and small $\varepsilon$ this is below $k+\varepsilon$, but the space is exponential in $k$ and a rank $\rho$ (the common rank if known in advance~\cite[Section~5]{feldman2022}). Two other bounds require random order, so their factors are not directly comparable. For linear weights on matroid $p$-parity, Buchbinder, Feldman, Liu, and Sarkar~\cite[Proposition~1.3, Corollary~1.4]{buchbinder2026} obtain $p+\varepsilon$ by exact FPT-time enumeration over stored items. For nonnegative linear weights on bounded-exchange families including $p$-matroid intersection, Aggarwal~\cite[Theorem~2, Proposition~18]{aggarwal2026} gives $p/(1-e^{-p})+\varepsilon$ in $O(r(1+1/\varepsilon))$ words, polynomial time only for fixed $p$. None of these three results analyzes the GJS stack or settles Conjecture~23 for three or more general matroids. Offline antecedents are the fractional matroid matching polytope of Vande Vate~\cite{vandevate1992}, optimization over it by Gijswijt and Pap~\cite{gijswijt2013}, algebraic fractional linear matroid parity by Oki and Soma~\cite{oki2024}, matroid $d$-parity by Lee, Sviridenko, and Vondr\'ak~\cite{lee2013}, and fractional subspace packing posed by Hirai~\cite[Equation~(1.1), p.~2]{hirai2026}.

For every $k\ge1$ we prove Conjecture~23 after discarding loops. For modular flats of rank at most $k$ in any finite-rank matroid, our \emph{label-guarded all-or-nothing reverse scan} (Figure~\ref{fig:hero}(a)) gives $w(T)\ge\sum_{e\in R}g_e$ on every retained subsequence $R$.

\begin{figure}[t]
  \centering
  \begin{minipage}[c]{0.565\linewidth}
  \includegraphics[width=\linewidth]{figures/guard_and_pruning.png}
  \end{minipage}\hfill
  \begin{minipage}[c]{0.415\linewidth}
  \caption{(a)~On \cite[Lemma~1]{garg2021} with $\varepsilon = 0.1$, naive reverse greedy selects $\{d,c\}$ of weight $\val{gjs_l1_naive}$; the componentwise guard detects $a \in Q^{(2)}(c)$, skips $c$ and $b$, and outputs $\{d,a\}$ of weight $\val{gjs_l1_guarded} = g(S)$. (b)~At $\alpha = 5/4$ the pruned factor $\alpha k / (1 - \alpha^{-L})$ falls from $\val{fig1b_l1_k2}$, $\val{fig1b_l1_k3}$, $\val{fig1b_l1_k4}$ at $L=1$ toward $\alpha k$.}
  \label{fig:hero}
  \end{minipage}
\end{figure}

Adapted bases (Section~\ref{sec:setup}) yield the scan and pruning bounds (Sections~\ref{sec:reverse} and~\ref{sec:pruning}). Sections~\ref{sec:scope} to~\ref{sec:lean} give applications, $\val{total_runs}$ finite checks and Lean~4 coverage.

\subsection{Setup, Objects, and Algorithms}\label{sec:setup-overview}

Fix an integer $k \ge 0$, with $k \ge 1$ whenever nonempty streams arrive. Let $M$ be a matroid on a ground set $E_M$ (possibly infinite) with rank function $\rho : 2^{E_M} \to \mathbb{N}$ and finite rank $r = \rho(E_M)$. We require $\rho(\emptyset) = 0$, monotonicity, submodularity $\rho(X \cup Y) + \rho(X \cap Y) \le \rho(X) + \rho(Y)$, the bound $\rho(s) \le |s|$ for finite $s \subseteq E_M$, and finite attainment: every $X \subseteq E_M$ contains a finite $s$ with $\rho(s) = \rho(X)$. Write $\operatorname{cl}(X) = \{x \in E_M : \rho(X \cup \{x\}) = \rho(X)\}$. A set $F$ is a \emph{flat} when $\operatorname{cl}(F) = F$, a finite set $s$ is \emph{independent} when $\rho(s) = |s|$, and a finite independent $s \subseteq B$ with $\rho(s) = \rho(B)$ is a \emph{basis} of $B$. The \emph{rank drop} of $B, F \subseteq E_M$ is $D(B, F) = \rho(B) + \rho(F) - \rho(B \cup F)$, and a flat $B$ is \emph{modular} if $D(B, F) = \rho(B \cap F)$ for every flat $F$ of $M$. Items $e \in \{0, \dots, n-1\}$ of a finite stream arrive in order, each with a block $B_e \subseteq E_M$ of rank $1 \le d_e = \rho(B_e) \le k$ and a real weight $w_e$; distinct items may carry the same flat. A set $I \subseteq \{0, \dots, n-1\}$ is a \emph{packing} if $\rho(\bigcup_{e \in I} B_e) = \sum_{e \in I} \rho(B_e)$.
A vector $x \in \mathbb{R}_{\ge 0}^n$ is a \emph{feasible fractional packing} if $\sum_{e=0}^{n-1} D(B_e, F)\,x_e \le \rho(F)$ for every flat $F$ of $M$. Write $P = \sup\{\sum_e w_e x_e : x \text{ is a feasible fractional packing}\}$ and $w(I) = \sum_{e \in I} w_e$. For subspaces $B_e$ of $K^r$, $D(B_e, F) = \dim_K(B_e \cap F)$, giving the feasible region of Hirai's unweighted program~\cite[Equation~(1.1), p.~2]{hirai2026} and, for lines of rank $2$, the polytope of Vande Vate~\cite{vandevate1992}.

Let $P_{\mathrm{pts}}$ be a finite list of labeled point occurrences $(x, \ell) \in E_M \times \mathbb{R}$. For $t > 0$ put $P_{\ge t} = \{x : \exists (x, \ell) \in P_{\mathrm{pts}},\ \ell \ge t\}$ and $F_t = \operatorname{cl}(P_{\ge t})$. The \emph{price} of $B$ against $P_{\mathrm{pts}}$ is the finite staircase integral
\[
  c(B) \;=\; \int_0^\infty D(B, F_t)\,dt \;=\; \sum_{m=1}^{q} (t_m - t_{m-1})\,D(B, F_{t_m}),
\]
where $0 = t_0 < t_1 < \dots < t_q$ are the distinct positive labels in $P_{\mathrm{pts}}$. The \emph{height} of $x \in E_M$ is $a(x) = \max(\{0\} \cup \{\ell > 0 : (y, \ell) \in P_{\mathrm{pts}},\ x \in F_\ell\})$, which equals $\max(\{0\} \cup \{t > 0 : x \in F_t\})$ for every nonloop $x$. An ordered list $b = (b_1, \dots, b_d)$ without duplicates is an \emph{adapted basis} of $B$ relative to $P_{\mathrm{pts}}$ if $\{b_1,\dots,b_d\}$ is a basis of $B$, $a(b_1) \ge \dots \ge a(b_d)$, and $\{b_j : b_j \in F_t\}$ is a basis of $B \cap F_t$ for every $t > 0$.

\paragraph{Unpruned streaming algorithm ($\alpha \ge 1$).}
Start with an empty history $H$. On arrival of $e = (B_e, w_e)$, compute $c_e = c(B_e)$ against the labeled points of $H$ and admit $e$ if and only if $w_e > \alpha c_e$. An admitted item gets gain $g_e = w_e - c_e > 0$, an adapted basis $b_1,\dots,b_d$ of $B_e$ (requiring local modularity, $D(B_e, F_t) = \rho(B_e \cap F_t)$ for $t > 0$) and labels $u_j = a(b_j) + g_e$; its record $r_e = (e, B_e, w_e, c_e, g_e, (b_j), (a(b_j)), (u_j))$ is appended to $H$. Write $W = \sum_{e \in H} \rho(B_e)\,g_e$.

\paragraph{Exchange-chain pruned algorithm ($\alpha > 1$, $L \ge 1$).}
Maintain \emph{exchange chains} of labeled points whose tips form a basis of all inserted points. At arrival $e$, compute $c_e$ against the live records $R_{\mathrm{live}}$, those referenced among the last $L$ entries (the $L$-tail) of some chain. If $w_e > \alpha c_e$, form $r_e$ and process each $(b_j, u_j)$: if the tips do not span $b_j$, it starts a new chain; otherwise it replaces a minimum-label tip in the fundamental circuit $C$ of $b_j$ among the tips. Exactly the records referenced in the $L$-tails are retained.

\paragraph{Label-guarded all-or-nothing reverse scan.}
Given a chronologically ordered subsequence $R \subseteq H$ with its saved labels, start with $T = \emptyset$ and $A = \emptyset$ and scan $R$ in reverse stream order. For a record $r$ with strictly earlier retained prefix $U \subseteq R$, let $Q_j = \{x : (x, \ell) \text{ appears in } U,\ \ell \ge u_j\}$ for $1 \le j \le d_r$. Accept the whole record $r$ into $T$, and set $A \leftarrow A \cup \{b_1,\dots,b_{d_r}\}$, if and only if
\[
  b_j \;\notin\; \operatorname{cl}\bigl(A \cup Q_j \cup \{b_1,\dots,b_{j-1}\}\bigr)
  \qquad\text{for every } j \in \{1,\dots,d_r\},
\]
using the same pre-record set $A$ across all $j$.

\subsection{Main Theorems}\label{sec:main-theorems}

\begin{highlightbox}[breakable]
\begin{theorem}[Reverse-Scan Guarantee]\label{thm:reverse-scan}
Let $M$ be a finite-rank matroid, let $H$ be any valid admission history, and let $R$ be any chronological subsequence of $H$. The label-guarded reverse scan on $R$ returns a subsequence $T \subseteq R$ whose blocks form a packing, $\rho(\bigcup_{r \in T} B_r) = \sum_{r \in T} \rho(B_r)$, and whose weight satisfies $w(T) \ge \sum_{r \in R} g_r$.
\end{theorem}

\begin{theorem}[Unpruned Fractional Bound]\label{thm:unpruned}
Fix integers $n, k \ge 0$ and real $\alpha \ge 1$. Let $M$ be a finite-rank matroid and $(B_i, w_i)_{i=0}^{n-1}$ a finite stream of blocks with $1 \le \rho(B_i) \le k$. For any valid unpruned run with final history $H$ (requiring local modularity on admitted blocks) and reverse-scan output $T$, the chosen IDs $T_{\mathrm{id}}$ form a packing with record weight sum matching $\sum_{e \in T_{\mathrm{id}}} w_e$, and every feasible fractional packing $x \in \mathbb{R}_{\ge 0}^n$ satisfies
\[
  \sum_{i=0}^{n-1} w_i x_i \;\le\; \alpha W
  \qquad\text{and}\qquad
  \sum_{i=0}^{n-1} w_i x_i \;\le\; \alpha k \sum_{e \in T_{\mathrm{id}}} w_e.
\]
\end{theorem}

\begin{theorem}[Modular-Flat Existence and Factor $k$]\label{thm:conj23}
Fix integers $n, k \ge 0$, a finite-rank matroid $M$, and a finite stream $(B_i, w_i)_{i=0}^{n-1}$ of modular flats with $1 \le \rho(B_i) \le k$. At $\alpha = 1$, a valid unpruned run exists and its label-guarded reverse-scan output $T$ forms a packing on its chosen IDs $T_{\mathrm{id}}$ satisfying $\sum_{i=0}^{n-1} w_i x_i \le k \sum_{e \in T_{\mathrm{id}}} w_e$ for every feasible fractional packing $x$.
\end{theorem}

\begin{theorem}[Algorithm~2 Stack Equivalence and Conjecture~23]\label{thm:gjs-alg2-equiv}
Fix integers $k \ge 1$, $n \ge 0$, finite-rank matroids $M_1, \dots, M_k$ on a common ground set $E$, and a finite stream $(e_i, w_i)_{i=0}^{n-1}$ such that no $e_i$ is a loop in any $M_j$. In the direct-sum matroid $D = \bigoplus_{j=1}^k M_j$, set $B_i = \operatorname{cl}_D(\{(j, e_i) : 1 \le j \le k\})$, and let $S_t$ denote the stack produced after prefix $t \in \{0,\dots,n\}$ by the $k$-index Garg--Jordan--Svensson Algorithm~2 recurrence at threshold $\alpha \in \mathbb{R}$ with componentwise heights $a_{ij}$ (defined in Section~\ref{sec:scope}).
\begin{enumerate}
  \item For every real $\alpha$ and every valid unpruned direct-sum run $H$ on $(D, B, w, \alpha)$ (regardless of which parallel representatives in $\operatorname{cl}_{M_j}(\{e_i\})$ the adapted bases pick), at every prefix $t \in \{0,\dots,n\}$ the ordered saved ID list of $H_t$ equals that of $S_t$ and, for every $j \in \{1,\dots,k\}$ and $\tau > 0$, the $j$-th slice of the direct-sum level flat equals the $j$-th component level flat of $S_t$. At every arrival $i \in \{0,\dots,n-1\}$, $D_D(B_i, F_\tau^{(i)}) = \sum_{j=1}^k \mathbf{1}_{\{\tau \le a_{ij}\}}$ for all $\tau > 0$ and the direct-sum price equals $\sum_{j=1}^k a_{ij}$.
  \item At $\alpha = 1$, a valid unpruned direct-sum run exists whose final saved ID list equals that of the final Algorithm~2 stack $S_n$, whose label-guarded reverse-scan output $T_{\mathrm{id}}$ is contained in the IDs of $S_n$, satisfies $\rho_{M_j}(\{e_i : i \in T_{\mathrm{id}}\}) = |T_{\mathrm{id}}|$ for every $j \in \{1,\dots,k\}$, and satisfies $\sum_{i=0}^{n-1} w_i x_i \le k \sum_{e \in T_{\mathrm{id}}} w_e$ for every nonnegative vector $x \in \mathbb{R}_{\ge 0}^n$ obeying $\sum_{i : e_i \in F} x_i \le \rho_{M_j}(F)$ for all $j \in \{1,\dots,k\}$ and all flats $F$ of $M_j$.
\end{enumerate}
\end{theorem}
\end{highlightbox}

Conjecture~23~\cite[Section~6, p.~18]{garg2021} asks whether the Algorithm~2 stack contains a $k$-approximation. Theorem~\ref{thm:gjs-alg2-equiv} (Section~\ref{sec:scope}, via Corollary~\ref{cor:k-matroid}) identifies every valid direct-sum run with the stack of the natural $k$-index form of Algorithm~2, which sums all $k$ span thresholds once loops are discarded, and its part~(2) finds in the final stack a common independent set $T_{\mathrm{id}}$ within factor $k$ of the fractional optimum. This proves Conjecture~23 for every $k \ge 1$ after discarding loops. The theorem concerns the stack, not the extraction: the maximum-weight common independent subset that Algorithm~2 returns weighs at least $w(T_{\mathrm{id}})$, while the guarded scan may return less. On \cite[Lemma~1]{garg2021} with $\varepsilon = 0.1$ all four elements are saved, the guarded scan returns $\val{gjs_l1_guarded}$, and the best extraction attains $\val{gjs_l1_opt}$. Factor $k$, which GJS observed is tight for Algorithm~2, is attained by the witness of Theorem~\ref{thm:sharp-k} in $K^{k^2}$ over every field, even against the integral optimum on linear blocks.

\begin{theorem}[Sharpness of Factor $k$]\label{thm:sharp-k}
For every integer $k \ge 1$, every field $K$, and every real $\alpha \ge 1$, there exists a finite stream of $k+1$ unit-weight $k$-dimensional subspaces $B_0, \dots, B_k$ of the finite-dimensional space $K^{k^2}$ such that the integral packing optimum equals $k$, whereas in every valid unpruned run at threshold $\alpha$, only item $0$ is admitted and every packing contained in the saved stack has weight at most $1$.
\end{theorem}

\begin{highlightbox}[breakable]
\begin{theorem}[Bounded-Memory Exchange-Chain Pruning]\label{thm:pruned}
Fix integers $n, k \ge 0$, $L \ge 1$, and real $\alpha > 1$, and set $q = \alpha^{-L}$. Let $M$ be a finite-rank matroid of rank $r$ and $(B_i, w_i)_{i=0}^{n-1}$ a finite stream with $1 \le \rho(B_i) \le k$. For any valid exchange-chain pruned run (requiring local modularity against the live prefix on each admitted block) with history $H$ and final live records $R_{\mathrm{live}}$, the following hold at every prefix $t \in \{0, \dots, n\}$:
\begin{enumerate}
  \item the discarded rank-weighted gain satisfies $W_{\mathrm{del}}(t) \le q\,W(t)$;
  \item the live set holds at most $rL$ whole records, and at most $rL + 1$ records including any incoming item.
\end{enumerate}
Furthermore, the reverse-scan output $T$ on $R_{\mathrm{live}}$ forms a packing on its chosen IDs $T_{\mathrm{id}}$ with record weight sum matching $\sum_{e \in T_{\mathrm{id}}} w_e$, and every feasible fractional packing $x$ satisfies
\[
  \sum_{i=0}^{n-1} w_i x_i \;\le\; \alpha W
  \qquad\text{and}\qquad
  \sum_{i=0}^{n-1} w_i x_i \;\le\; \frac{\alpha k}{1 - q}\sum_{e \in T_{\mathrm{id}}} w_e.
\]
\end{theorem}

\begin{theorem}[Sharpness of Discarded Mass Coefficient]\label{thm:mass-loss-sharp}
For every $\alpha > 1$, integer $L \ge 1$, and real $\beta > \alpha$, on the one-point rank-$1$ matroid the $(L+1)$-item stream with weights $1, \beta, \dots, \beta^L$ admits a valid pruned run with $W = \beta^L$ and $W_{\mathrm{del}} = 1$, hence exact discarded fraction $\beta^{-L}$. Consequently, for every $c < \alpha^{-L}$ there exists $\beta' > \alpha$ yielding a valid pruned run with $W_{\mathrm{del}} > c\,W$.
\end{theorem}
\end{highlightbox}

Corollary~\ref{cor:eps-params} takes $\alpha = 1 + \varepsilon/(2k)$ and $L \ge \log(2(k+\varepsilon)/\varepsilon)/\log\alpha$ in Theorem~\ref{thm:pruned} to give factor $k + \varepsilon$ for every $k \ge 1$ and $\varepsilon > 0$. Local modularity is necessary and sufficient for adapted-basis heights to sum to the price.

\begin{theorem}[Exact Local Modularity Criterion]\label{thm:local-criterion}
Let $M$ be a finite-rank matroid, $P_{\mathrm{pts}}$ any finite list of real-labeled point occurrences with level flats $F_t$ ($t > 0$), and $B \subseteq E_M$ any subset. The following three conditions are equivalent:
\begin{enumerate}
  \item $D(B, F_t) = \rho(B \cap F_t)$ for every real $t > 0$;
  \item $B$ admits a duplicate-free ordered basis $(b_1,\dots,b_d)$ with nonincreasing heights $a(b_1) \ge \dots \ge a(b_d)$ satisfying $\sum_{j=1}^d a(b_j) = c(B)$;
  \item $B$ admits a duplicate-free ordered basis $(b_1,\dots,b_d)$ such that for every real gain $g > 0$, sequential insertion (assigning each $b_j$ its recomputed height $h_j$ over $P_{\mathrm{pts}} \cup \{(b_1, u_1), \dots, (b_{j-1}, u_{j-1})\}$ plus $g$) yields nonincreasing labels $u_1 \ge \dots \ge u_d$ and total recomputed height $\sum_{j=1}^d h_j = c(B)$.
\end{enumerate}
\end{theorem}

Live-stack marginal gains extend both algorithms to normalized nonnegative submodular objectives $f : 2^{\{0,\dots,n-1\}} \to \mathbb{R}_{\ge 0}$ ($f(\emptyset) = 0$, diminishing returns). Fix $\alpha > 1$, set $q = 0$ without pruning and $q = \alpha^{-L}$ with tail length $L \ge 1$, and define $C = 1 + kq/(1-q)$.

\begin{highlightbox}[breakable]
\begin{theorem}[Monotone Submodular Streaming Bound]\label{thm:submod-monotone}
Fix $k \ge 1$, $\alpha > 1$, and either no pruning ($q = 0$) or tail length $L \ge 1$ ($q = \alpha^{-L}$). Let $M$ be a finite-rank matroid, $(B_i)_{i=0}^{n-1}$ a finite stream with $1 \le \rho(B_i) \le k$, and $f$ a monotone normalized nonnegative submodular function on $\{0,\dots,n-1\}$. In any valid deterministic live-stack marginal-weight run (requiring each admitted block to satisfy the local modularity equality $D(B_i, F_t) = \rho(B_i \cap F_t)$ against the pre-arrival live prefix at every level $t > 0$) with final reverse-scan output $T$, the output $T$ is a packing and every packing $O$ satisfies
\[
  f(O) \;\le\; C\left(\alpha k + \frac{\alpha}{\alpha - 1}\right) f(T).
\]
\end{theorem}

\begin{theorem}[General Nonnegative Submodular Streaming Bound]\label{thm:submod-general}
Under the hypotheses of Theorem~\ref{thm:submod-monotone} without monotonicity of $f$, set $p = 1/(1 + \alpha k)$ and consider any causal randomized run over the finite Boolean coin cube $\{0,1\}^n$ equipped with the independent $\mathrm{Bernoulli}(p)$ product measure on a fixed stream and objective, where on every coin path $\omega \in \{0,1\}^n$ each passing item $i$ is admitted if and only if $\omega_i = 1$, every admitted block satisfies local modularity $D(B_i, F_t) = \rho(B_i \cap F_t)$ against the pre-arrival live prefix on that path at every level $t > 0$, and the pre-coin state depends only on $\omega_0,\dots,\omega_{i-1}$. Every realization outputs a packing $T(\omega)$, and every fixed packing $O$ satisfies
\[
  f(O) \;\le\; \frac{C}{1 - p}\left(\alpha k + \frac{\alpha}{\alpha - 1}\right) \mathbb{E}\bigl[f(T(\omega))\bigr].
\]
\end{theorem}
\end{highlightbox}

Corollaries~\ref{cor:submod-mono-opt} and~\ref{cor:submod-gen-opt} optimize the unpruned factors ($C = 1$, or $C$ held fixed): $\alpha = 1 + 1/\sqrt{k}$ gives $k + 1 + 2\sqrt{k}$ and $\alpha = 1 + \sqrt{k+1}/k$ gives $k + 2 + 2\sqrt{k+1}$. At $k = 2$ these are $3 + 2\sqrt{2} \le \val{submod_mono_k2}$ and $4 + 2\sqrt{3} \le \val{submod_gen_k2}$, the leading terms of the bounded-memory two-matroid bounds of GJS~\cite[Theorem~19]{garg2021}. They match the matching and $b$-matching constants of Levin and Wajc~\cite[Theorems~1.2, 4.5, and~5.2]{levin2021} ($b_v = 1$ in the non-monotone case) and of Huang and Sellier~\cite[Theorem~2]{huang2024}, and their hypergraph-plus-matroid constants~\cite[Theorems~36 and~38]{huang2024} at $k_{\mathrm{HS}} + 1 = k$. For $k\ge 1$ matroids and modular flats, pruning multiplies our two submodular bounds by $C$ at their respective $\alpha$ values.

\section{Rank, Fractional Feasibility, and the Local Modularity Criterion}\label{sec:setup}

\begin{proposition}[Fractional Benchmark Feasibility]\label{prop:frac-feas}
Let $M$ be a finite-rank matroid and $(B_e)_{e \in \iota}$ a finite family of subsets of $E_M$ (not required to be modular). For every packing $I \subseteq \iota$, its indicator vector $x_e = \mathbf{1}_{e \in I}$ is a feasible fractional packing.
\end{proposition}

\begin{proof}
Fix a flat $F$. Since $\rho(X \cup Y) - \rho(Y)$ is nonincreasing in $Y$, telescoping over an ordering of $I$ gives $\rho(F \cup \bigcup_{e \in I} B_e) - \rho(F) \le \sum_{e \in I} (\rho(B_e \cup F) - \rho(F))$. With the packing identity $\sum_{e \in I} \rho(B_e) = \rho(\bigcup_{e \in I} B_e)$ this gives
\[
  \sum_{e \in I} D(B_e, F)
  \;=\; \sum_{e \in I} \rho(B_e) - \sum_{e \in I} \bigl(\rho(B_e \cup F) - \rho(F)\bigr)
  \;\le\; \rho\Bigl(\bigcup_{e \in I} B_e\Bigr) + \rho(F) - \rho\Bigl(F \cup \bigcup_{e \in I} B_e\Bigr)
  \;\le\; \rho(F),
\]
where the last step is monotonicity.
\end{proof}

Adding one point raises rank by $0$ or $1$, and closure is monotone and idempotent, so points of $\operatorname{cl}(X)$ change neither rank nor closure. By finite rank, every independent subset of $X$ extends greedily to a finite basis of $X$.

\begin{lemma}[Existence of Adapted Bases]\label{lem:adapted-basis}
For every finite-rank matroid $M$, finite list $P_{\mathrm{pts}}$ of labeled point occurrences, and subset $B \subseteq E_M$, there exists an adapted ordered basis $b = (b_1, \dots, b_d)$ of $B$ relative to $P_{\mathrm{pts}}$.
\end{lemma}

\begin{proof}
With no positive label, every basis works, since all heights are $0$ and $B \cap F_t = B \cap \operatorname{cl}(\emptyset)$ has rank $0$ for $t > 0$. Otherwise let $t_q > \dots > t_1 > 0$ be the distinct positive labels. Set $t_{q+1}>t_q$, so $F_{t_{q+1}}=\operatorname{cl}(\emptyset)$. Take a basis of $B \cap F_{t_q}$, extend it successively to bases of $B \cap F_{t_{q-1}}, \dots, B \cap F_{t_1}$ and of $B$, and list points in order of addition as $b = (b_1, \dots, b_d)$. A point added at stage $t_m$ lies in $F_{t_m} \setminus F_{t_{m+1}}$, so heights are nonincreasing. For $t > 0$, $F_t$ is $F_{t_m}$ with $t_m$ the least label at least $t$, or $\operatorname{cl}(\emptyset)$ when $t > t_q$, so $\{b_j : b_j \in F_t\}$ is the basis built at that level.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local-criterion}]
The functions $t \mapsto D(B, F_t)$ and $t \mapsto \rho(B \cap F_t)$ are left-continuous steps, constant on each $(t_{m-1}, t_m]$ and zero for $t > t_q$, and $\rho(B \cap F_t) \le D(B, F_t)$.

\emph{$(1) \Leftrightarrow (2)$.} For an ordered basis $b$ of $B$, the count $N_b(t) = |\{j : b_j \in F_t\}|$ satisfies $N_b(t) \le \rho(B \cap F_t) \le D(B, F_t)$, since the points of $b$ in $F_t$ are independent in $B \cap F_t$. As $b_j \in F_t$ exactly when $t \le a(b_j)$, $\int_0^\infty N_b = \sum_{j=1}^d a(b_j)$. Under $(2)$ the nonnegative step integrand $D(B, F_t) - N_b(t)$ integrates to $0$, so $N_b(t) = \rho(B \cap F_t) = D(B, F_t)$ for all $t > 0$, which is $(1)$. Conversely, under $(1)$ an adapted basis from Lemma~\ref{lem:adapted-basis} has $N_b(t) = D(B, F_t)$, and integrating gives $(2)$.

\emph{$(1) \Leftrightarrow (3)$.} Under $(1)$ take an adapted basis $b$ and write $B_{<j} = \{b_1, \dots, b_{j-1}\}$. At each level $t > 0$ exactly the first $D(B, F_t) = \rho(B \cap F_t)$ points lie in $F_t$, and each remaining point raises rank by $1$ over $F_t$. Hence
\begin{equation}\label{eq:span-equiv}
  b_j \in \operatorname{cl}(F_t \cup B_{<j}) \quad\Longleftrightarrow\quad t \le a(b_j).
\end{equation}
Fix $g > 0$ and insert $b_1,\dots,b_d$ in order. If $b_1,\dots,b_{j-1}$ received heights $a(b_i)$ and labels $a(b_i) + g$, then at level $t$ the earlier points with label at least $t$ form a subset of $B_{<j}$, which by~\eqref{eq:span-equiv} cannot span $b_j$ over $F_t$ when $t > a(b_j)$. Thus $h_j = a(b_j)$, labels are nonincreasing, and $\sum_{j=1}^d h_j = c(B)$.

Conversely, assume $(3)$ for one $g > 0$ with heights $h_j$ and labels $u_j = h_j + g$, so $h_1 \ge \dots \ge h_d$. Insertion only enlarges level closures, so $a(b_j) \le h_j$. If $h_j > 0$, at $t = h_j$ every earlier $b_i$ has $h_i \ge t$ and, by strong induction, lies in $F_t$; idempotence gives $b_j \in F_t$, so $a(b_j) \ge h_j$. Hence $\sum_{j=1}^d a(b_j) = c(B)$, which is $(2)$.
\end{proof}

\begin{proposition}[Non-Modular Boundary in $U_{3,4}$]\label{prop:u34-boundary}
In the four-point uniform rank-$3$ matroid $U_{3,4}$ with rank $\rho(X) = \min(3, |X|)$, let $B = \{0, 1\}$ and $P_{\mathrm{pts}} = [(2, 1), (3, 1)]$. Then $B$ is a flat of $U_{3,4}$ with price $c(B) = 1$, individual heights $a(0) = a(1) = 0$, and local modularity fails: it is false that $D(B, F_t) = \rho(B \cap F_t)$ for every $t > 0$.
\end{proposition}

\begin{proof}
Here $F_1 = \operatorname{cl}(\{2, 3\}) = \{2, 3\}$ has rank $2$ and $B \cup F_1$ has rank $3$, so $D(B, F_1) = 1$ on $(0, 1]$ and $c(B) = 1$, while $B \cap F_1 = \emptyset$ gives $a(0) = a(1) = 0$.
\end{proof}

\section{Stream Rank Accounting and the Label-Guarded Reverse Scan}\label{sec:reverse}

\paragraph{Integrated rank and dual certificate.}
Let $H$ be a valid admission history and $K_t$ the closure of all point occurrences in $H$ of label at least $t > 0$. Insert the adapted basis of $r_e$ in order, counting only labels $u_j=a_j+g_e\ge t$. As $u_1\ge\dots\ge u_d$, each counted $b_j$ follows all its predecessors. By~\eqref{eq:span-equiv} its rank increment over $F_t\cup\{b_1,\dots,b_{j-1}\}$ is $1$ exactly for $a_j<t\le u_j$. Each basis point thus contributes $g_e$ after integration, and summing over $H$ gives
\begin{equation}\label{eq:rank-integral}
  \int_0^\infty \rho(K_t)\,dt \;=\; \sum_{e \in H} \rho(B_e)\,g_e \;=:\; W.
\end{equation}
The final charge of $e$ is $z_e = \int_0^\infty D(B_e, K_t)\,dt$. Since $F_t \subseteq K_t$ at arrival, $z_e \ge c_e$. For admitted $e$, each $b_j$ lies in $K_t$ for $t \le u_j$, so $D(B_e, K_t) \ge |\{j : t \le u_j\}|$, and integrating gives
\begin{equation}\label{eq:final-charge}
  z_e \;\ge\; \sum_{j=1}^{d_e} u_j \;=\; c_e + d_e g_e.
\end{equation}
For a feasible packing $x$, integrating $\sum_e D(B_e, K_t)\,x_e \le \rho(K_t)$ gives $\sum_e z_e x_e \le W$ by~\eqref{eq:rank-integral}. At $\alpha \ge 1$ a rejected item has $w_e \le \alpha c_e \le \alpha z_e$, and an admitted one has $w_e = c_e + g_e \le c_e + d_e g_e \le z_e$. Summing against $x_e \ge 0$ yields $P \le \alpha W$.

\begin{proof}[Proof of Theorem~\ref{thm:reverse-scan}]
Fix a chronological subsequence $R \subseteq H$ with its basis orders and labels. For a sublist $U$ of $R$ and $A \subseteq E_M$, let $U_t$ be the points of $U$ with label at least $t > 0$, and define $J(U, A) = \int_0^\infty (\rho(U_t \cup A) - \rho(A))\,dt$. For a record $e$ following the prefix $U$, let $m_e(A) = J(Ue, A) - J(U, A)$ and $s_e = m_e(\emptyset)$. At each level, $\rho((Ue)_t \cup A) - \rho(U_t \cup A)$ splits into rank increments of the points $\{b_j : u_j \ge t\}$, each nonincreasing in $A$, so $m_e(A)$ is nonincreasing. Since $U_t \subseteq H'_t$ for the admission prefix $H'$ of $e$, \eqref{eq:span-equiv} still gives each $b_j$ increment $1$ on $(a_j, u_j]$, so $s_e \ge d_e g_e$.

During the scan, let $V$ be the unprocessed prefix of $R$, $T$ the accepted records and $A$ the union of their bases, and track $\Phi = w(T) + J(V, A) - \sum_{r \in V} (s_r - g_r)$. Initially $J(R, \emptyset) = \sum_{r \in R} s_r$ by telescoping, so $\Phi_{\mathrm{init}} = \sum_{r \in R} g_r$; at the end $\Phi_{\mathrm{final}} = w(T)$. Consider one step processing the last record $e$ of $V = Ue$.

\emph{Case 1 (skip $e$).} Some $b_j \in \operatorname{cl}(A \cup Q_j \cup B_{<j})$ with $Q_j = U_{u_j}$. For $t \in (a_j, u_j]$, $Q_j \subseteq U_t$ and $B_{<j}$ has labels at least $u_j \ge t$, so the increment of $b_j$ drops from $1$ to $0$ on the whole gain interval, and $s_e - m_e(A) \ge g_e$. As $T$ and $A$ are unchanged, $\Delta\Phi = (s_e - g_e) - (J(Ue, A) - J(U, A)) = s_e - m_e(A) - g_e \ge 0$.

\emph{Case 2 (accept $e$).} Every $b_j \notin \operatorname{cl}(A \cup Q_j \cup B_{<j})$, so adding $B_e$ raises $\rho(A)$ by $d_e$, keeping $\rho(A) = \sum_{r \in T} \rho(B_r)$. With $A' = A \cup \{b_1,\dots,b_{d_e}\}$ we claim
\begin{equation}\label{eq:take-identity}
  J(Ue, A) - J(U, A') \;=\; \sum_{j=1}^{d_e} u_j.
\end{equation}
Fix $t > 0$. The points of $e$ with label at least $t$ form an initial segment $\{b_1,\dots,b_h\}$. Each $b_j$ with $j > h$ has $U_t \subseteq Q_j$ and so $b_j \notin \operatorname{cl}(A \cup U_t \cup B_{<j})$. Hence $\rho(U_t \cup A') - \rho((Ue)_t \cup A) = d_e - h$, and subtracting from $\rho(A') - \rho(A) = d_e$ gives $(\rho((Ue)_t \cup A) - \rho(A)) - (\rho(U_t \cup A') - \rho(A')) = h = |\{j : t \le u_j\}|$. Integration proves~\eqref{eq:take-identity}. Since $w_e = c_e + g_e$ and $\sum_{j=1}^{d_e} u_j = c_e + d_e g_e$, acceptance changes the potential by $\Delta\Phi = w_e - \sum_{j=1}^{d_e} u_j + (s_e - g_e) = s_e - d_e g_e \ge 0$. Hence $w(T) = \Phi_{\mathrm{final}} \ge \Phi_{\mathrm{init}} = \sum_{r \in R} g_r$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:unpruned} and~\ref{thm:conj23}]
The IDs of $T$ are distinct and form a packing. Theorem~\ref{thm:reverse-scan} with $R = H$ gives $k\,w(T) \ge \sum_{e \in H} \rho(B_e)\,g_e = W$, and $P \le \alpha W$ gives Theorem~\ref{thm:unpruned}. For Theorem~\ref{thm:conj23}, modularity gives local modularity at every arrival and Lemma~\ref{lem:adapted-basis} an adapted basis at every admission, so induction builds a valid unpruned run at $\alpha = 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-k}]
In $K^{k^2}$ with basis $\{e_{(a, b)} : 0 \le a, b < k\}$, let $B_0 = \operatorname{span}\{e_{(a,0)}\}_a$ and $B_i = \operatorname{span}\{e_{(i-1,b)}\}_b$ for $1 \le i \le k$, all of weight $1$ and modular of rank $k$ (Proposition~\ref{prop:linear-modular}). The rows pack with weight $k$, which is optimal by dimension. On the stream $B_0, B_1, \dots, B_k$ with $\alpha \ge 1$, item $0$ is admitted with $g_0 = 1$. Each row meets $F_1 = B_0$ in a line, so $c_i = 1$ and $w_i = 1 \le \alpha$ fails the strict test. The stack is $\{0\}$, of packing weight at most $1$.
\end{proof}

\section{Bounded-Memory Exchange-Chain Pruning}\label{sec:pruning}

GJS~\cite[Algorithms~3 and~5]{garg2021} prune by gain thresholds. Huang and Sellier~\cite[Section~4.1, Algorithm~4]{huang2024} already replace the circuit element of minimum reduced weight at the queue tops of one arbitrary matroid, and state that their queue caps for $b$-matching extend to a matroid constraint~\cite[Appendix~A, Remark~52]{huang2024}. We make this replacement for the basis points of whole blocks, keep a record while any $L$-tail references it, so at most $rL$ records, and prove the loss coefficient $\alpha^{-L}$ sharp (Theorem~\ref{thm:mass-loss-sharp}).

\paragraph{Fundamental circuits and level-closure preservation.}
For a finite independent $I$ with $b \in \operatorname{cl}(I)$, put $C(I, b) = \{y \in I : b \notin \operatorname{cl}(I \setminus \{y\})\}$. If $S_1, S_2 \subseteq I$ both span $b$, submodularity and independence of $S_1 \cup S_2$ show that $S_1 \cap S_2$ spans $b$. So $C(I, b)$ is the unique minimal subset of $I$ spanning $b$, and for $y \in C(I, b)$ the swap $(I \setminus \{y\}) \cup \{b\}$ is independent with the same closure.

In a pruned run we maintain two invariants by induction on point insertions $(b_j, u_j)$. (i) The active tips form an independent set $I$ with $\operatorname{cl}(\{x \in I : \ell(x) \ge t\}) = K_t$ for every $t > 0$, where $K_t$ is the level-$t$ closure of the full history. (ii) Within each chain, successive tip labels grow by a factor exceeding $\alpha$, and gains equal the label increments $\ell_m - \ell_{m-1}$ ($\ell_0 = 0$). Insert $b_j$ with height $a_j$ and label $u_j = a_j + g_e$.
\begin{itemize}
  \item If $b_j \notin \operatorname{cl}(I)$, then $a_j = 0$, and a new chain with gain $u_j$ keeps both invariants.
  \item Otherwise a subset of $I$ spans $b_j$ exactly when it contains $C(I, b_j)$, so $\min_{y \in C(I, b_j)} \ell(y) = a_j$ by (i) and~\eqref{eq:span-equiv}. As $w_e > \alpha c_e$ and $a_j \le c_e$, $u_j > a_j + (\alpha - 1) c_e \ge \alpha a_j$. Replacing a tip $y^* \in C(I, b_j)$ of label $a_j$ by $(b_j, u_j)$ keeps independence, adds gain $u_j - a_j$, and keeps level closures: for $t > a_j$ no tip of label at least $t$ was removed, and for $t \le a_j$ the rest of $C(I, b_j)$ and $b_j$ span $y^*$.
\end{itemize}
Active tips lie in the live $L$-tails and live records lie in $H$, so the live stack has the level closures of $H$, and prices, adapted bases, \eqref{eq:rank-integral} and~\eqref{eq:final-charge} hold for $H$ although the algorithm reads only $R_{\mathrm{live}}$.

\begin{proposition}[Existence of Pruned Runs]\label{prop:pruned-exists}
For every finite-rank matroid $M$, finite stream of modular flats $(B_i, w_i)_{i=0}^{n-1}$, real $\alpha > 1$, and integer $L \ge 1$, there exists a valid exchange-chain pruned run.
\end{proposition}

\begin{proof}
Induct on the stream. If $w_i \le \alpha c_i$, nothing changes. Otherwise modularity and Lemma~\ref{lem:adapted-basis} give an adapted basis, and each point starts a new chain or replaces a minimum-label tip of $C(I, b_j)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pruned}]
Active tips are independent, so there are at most $r$ chains, each with at most $L$ occurrences in its tail. Hence at most $rL$ record IDs are live, and $rL + 1$ with an incoming record. A chain with labels $0 = v_0 < v_1 < \dots < v_m$ has $v_{s} > \alpha v_{s-1}$ and gains $v_s - v_{s-1}$, so its gain telescopes to $v_m$, and the gain outside the $L$-tail is $0$ if $m \le L$ and $v_{m-L} < q\,v_m$ otherwise. All occurrences of a dropped record lie outside the tails, so summing over chains gives $W_{\mathrm{del}}(t) \le \sum_{\text{chains}} v_{\max(0, m-L)} \le q \sum_{\text{chains}} v_m = q\,W(t)$. Finally, $R_{\mathrm{live}}$ is a chronological subsequence of $H$ with rank-weighted gain at least $(1 - q)W$, and Theorem~\ref{thm:reverse-scan} gives $k\,w(T) \ge k\sum_{e \in R_{\mathrm{live}}} g_e \ge \sum_{e \in R_{\mathrm{live}}} \rho(B_e)\,g_e = W - W_{\mathrm{del}} \ge (1 - q)W$. With $\sum_i w_i x_i \le \alpha W$, dividing by $1 - q > 0$ yields the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mass-loss-sharp}]
Stream $L+1$ copies of the point of the one-point rank-$1$ matroid with weights $w_i = \beta^i$ ($0 \le i \le L$), $\beta > \alpha$. Item $0$ is admitted with label $1$. Inductively $c_i = \beta^{i-1}$ and $w_i > \alpha \beta^{i-1}$, so item $i$ is admitted with gain $\beta^i - \beta^{i-1}$. The gain telescopes to $W = \beta^L$, and only item $0$ leaves the tail, so $W_{\mathrm{del}}/W = \beta^{-L}$. For $c < \alpha^{-L}$, continuity gives $\beta' > \alpha$ with $(\beta')^{-L} > c$.
\end{proof}

\begin{corollary}[Parameters for Factor $k + \varepsilon$]\label{cor:eps-params}
For every integer $k \ge 1$ and real $\varepsilon > 0$, let $\alpha = 1 + \varepsilon/(2k)$. Then $\alpha > 1$, and every integer $L \ge 1$ satisfying $L \ge \log(2(k+\varepsilon)/\varepsilon)/\log\alpha$ yields $\alpha k / (1 - \alpha^{-L}) \le k + \varepsilon$.
\end{corollary}

\begin{proof}
Here $\alpha k = k + \varepsilon/2$, and the condition on $L$ gives $q \le \frac{\varepsilon}{2(k+\varepsilon)}$, so $1 - q \ge \frac{2k + \varepsilon}{2(k+\varepsilon)}$ and $\alpha k / (1 - q) \le k + \varepsilon$.
\end{proof}

With $\beta = \alpha + \delta$ and fixed $L$, the witness ratio to $q$ is $(W_{\mathrm{del}}/W)/q = (\alpha/\beta)^L = (1 + \delta/\alpha)^{-L} = 1 - L\delta/\alpha + O(\delta^2) < 1$, which tends to $1$ as $\delta \downarrow 0$, while for fixed $\beta > \alpha$ it tends to $0$ as $L \to \infty$.

\section{Scope Reductions: \texorpdfstring{$k$}{k}-Matroid Intersection and Linear Matroid Parity}\label{sec:scope}

\paragraph{Stack equivalence with GJS Algorithm~2.}
Algorithm~2 of GJS~\cite[Section~3.2, p.~7]{garg2021} is printed for two matroids at threshold $1$ and then extracts a maximum-weight common independent subset of its stack; Theorem~\ref{thm:gjs-alg2-equiv} concerns the stack. Its $k$-index form on finite-rank matroids $M_1, \dots, M_k$ over $E$, with non-loop items $(e_i, w_i)_{i=0}^{n-1}$ and threshold $\alpha \in \mathbb{R}$, starts from $S_0 = \emptyset$, and item $i$ computes $a_{ij} = \max(\{0\} \cup \{t > 0 : e_i \in \operatorname{cl}_{M_j}(\{e_h : h \in S_i,\ u_{hj} \ge t\})\})$ for each $j$, sets $c_i^{\mathrm{alg}} = \sum_{j=1}^k a_{ij}$, and admits $i$ into $S_{i+1}$ exactly when $w_i > \alpha c_i^{\mathrm{alg}}$, with gain $g_i^{\mathrm{alg}} = w_i - c_i^{\mathrm{alg}}$ and labels $u_{ij} = a_{ij} + g_i^{\mathrm{alg}}$.

\begin{corollary}[Direct-Sum $k$-Matroid Intersection Reduction]\label{cor:k-matroid}
Under the hypotheses of Theorem~\ref{thm:gjs-alg2-equiv}, in $D = \bigoplus_{j=1}^k M_j$ with $B_i = \operatorname{cl}_D(\{(j, e_i) : 1 \le j \le k\})$, there exists a valid unpruned run at $\alpha = 1$ whose label-guarded reverse-scan output $T_{\mathrm{id}}$ satisfies $\rho_{M_j}(\{e_i : i \in T_{\mathrm{id}}\}) = |T_{\mathrm{id}}|$ for every $j \in \{1,\dots,k\}$ and $\sum_{i=0}^{n-1} w_i x_i \le k \sum_{e \in T_{\mathrm{id}}} w_e$ for every feasible fractional packing $x$ of $(D, B)$.
\end{corollary}

\begin{proof}
In $D$, $\rho_D(X) = \sum_{j=1}^k \rho_{M_j}(X_j)$ and $(\operatorname{cl}_D(X))_j = \operatorname{cl}_{M_j}(X_j)$. Each slice $L_{ij} = \operatorname{cl}_{M_j}(\{e_i\})$ has rank $1$, and a rank-$1$ flat $L$ is modular: either $L \subseteq F$ and $D(L, F) = 1 = \rho(L \cap F)$, or $L \cap F = \operatorname{cl}(\emptyset)$ and $D(L, F) = 0$. Summing over $j$, $B_i$ is a modular flat of rank $k$. A set $T$ packs in $D$ exactly when $\rho_{M_j}(\{e_i : i \in T\}) = |T|$ for every $j$, and Theorem~\ref{thm:conj23} gives the claim. The same construction covers matchoids with $1 \le d_e \le k$ local matroids per item.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gjs-alg2-equiv}]
Fix $\alpha$ and a valid unpruned direct-sum run $H$. Induct on $t \in \{0,\dots,n\}$, maintaining that the saved ID lists of $H_t$ and $S_t$ agree and that for every $\tau > 0$ and $j$ the level flat $F_\tau^{(t)} = \operatorname{cl}_D((H_t)_{\ge \tau})$ satisfies $(F_\tau^{(t)})_j = \operatorname{cl}_{M_j}(\{e_h : h \in S_t,\ u_{hj} \ge \tau\})$. At $t = 0$ both sides are $\operatorname{cl}_{M_j}(\emptyset)$. At arrival $i$, $D_D(B_i, F_\tau^{(i)}) = \sum_{j=1}^k D_{M_j}(L_{ij}, (F_\tau^{(i)})_j)$, whose $j$-th summand is $1$ exactly when $\tau \le a_{ij}$, so $D_D\bigl(B_i, F_\tau^{(i)}\bigr) = \sum_{j=1}^k \mathbf{1}_{\{\tau \le a_{ij}\}}$, and $c_i = \int_0^\infty D_D\bigl(B_i, F_\tau^{(i)}\bigr)\,d\tau = \sum_{j=1}^k a_{ij} = c_i^{\mathrm{alg}}$. Hence admission and gain agree. If $i$ is admitted, an adapted basis of $B_i$ has one non-loop point $(j, x_j)$ per coordinate with $\operatorname{cl}_{M_j}(\{x_j\}) = \operatorname{cl}_{M_j}(\{e_i\})$, which forces height $a_{ij}$ and label $u_{ij}$. Adding $(j, x_j)$ at levels $\tau \le u_{ij}$ turns $(F_\tau^{(i)})_j$ into $\operatorname{cl}_{M_j}((F_\tau^{(i)})_j \cup \{e_i\})$, proving part~(1).

For part~(2), Corollary~\ref{cor:k-matroid} at $\alpha = 1$ gives a valid run whose final ID list is that of $S_n$, so $T_{\mathrm{id}} \subseteq S_n$ is independent in every $M_j$. Let $x \ge 0$ satisfy $\sum_{i : e_i \in F_j} x_i \le \rho_{M_j}(F_j)$ for every flat $F_j$ of every $M_j$. For a flat $F$ of $D$, $D_D(B_i, F) = \sum_{j=1}^k \mathbf{1}_{\{e_i \in F_j\}}$, so $\sum_{i=0}^{n-1} D_D(B_i, F)\,x_i = \sum_{j=1}^k \sum_{i : e_i \in F_j} x_i \le \sum_{j=1}^k \rho_{M_j}(F_j) = \rho_D(F)$. Thus $x$ is feasible for $(D, B)$, and Corollary~\ref{cor:k-matroid} gives $\sum_{i=0}^{n-1} w_i x_i \le k \sum_{e \in T_{\mathrm{id}}} w_e$.
\end{proof}

\paragraph{Linear subspace packing and grouped-column linear matroid parity.}
In linear matroid parity, and matroid $k$-parity, over a field $K$, a set $I$ of items $P_i = [v_{i,1}, \dots, v_{i,d_i}]$ with $1 \le d_i \le k$ is feasible when the concatenated family $(v_{i,m})_{i \in I,\, 1 \le m \le d_i}$ is linearly independent. For $v\ne 0$, $[v,v]$ is infeasible although $\operatorname{span}_K(v)$ is a rank-$1$ modular flat. Discard every internally dependent group first, including any group containing a zero column.

\begin{proposition}[Modularity of Linear Subspaces]\label{prop:linear-modular}
Let $K$ be any field and $r \ge 0$ an integer. In the linear subspace matroid on $K^r$ with rank $\rho(X) = \dim_K \operatorname{span}_K(X)$, every linear subspace $W \le K^r$ is a modular flat.
\end{proposition}

\begin{proof}
Every subspace is a flat, and Grassmann's formula $\dim_K(W + F) + \dim_K(W \cap F) = \dim_K W + \dim_K F$ gives $D(W, F) = \rho(W \cap F)$.
\end{proof}

\begin{proposition}[Grouped-Column Linear Matroid Parity Correspondence and Streaming Bounds]\label{prop:linear-parity-streaming}
Let $K$ be any field, $r, n \ge 0$, and $k \ge 1$. Let $(P_i)_{i=0}^{n-1}$ be a finite stream of ordered vector lists $P_i = [v_{i,1}, \dots, v_{i,d_i}]$ in $K^r$ with weights $w_i \in \mathbb{R}$ such that each retained list satisfies $1 \le d_i \le k$ and is internally linearly independent over $K$ as an indexed family. Set $M$ to the linear subspace matroid on $K^r$ and $B_i = \operatorname{span}_K(P_i)$.
\begin{enumerate}
  \item For every $I \subseteq \{0,\dots,n-1\}$, the subspace packing condition $\dim_K(\sum_{i \in I} B_i) = \sum_{i \in I} \dim_K(B_i)$ is equivalent to $\dim_K \operatorname{span}_K(\bigcup_{i \in I} \{v : v \in P_i\}) = \sum_{i \in I} d_i$, and both are equivalent to linear independence over $K$ of the concatenated indexed family $(v_{i,m})_{i \in I,\, 1 \le m \le d_i}$.
  \item At $\alpha = 1$, there exists a valid unpruned run whose reverse-scan output $T_{\mathrm{id}}$ has linearly independent grouped columns and satisfies $\sum_{i=0}^{n-1} w_i x_i \le k \sum_{i \in T_{\mathrm{id}}} w_i$ for every feasible fractional packing $x$ of $(M, B)$ and $\sum_{i \in O} w_i \le k \sum_{i \in T_{\mathrm{id}}} w_i$ for every grouped-column independent set $O$.
  \item For every $\varepsilon > 0$, setting $\alpha = 1 + \varepsilon/(2k)$ and any integer $L \ge 1$ with $L \ge \log(2(k+\varepsilon)/\varepsilon)/\log\alpha$, there exists a valid exchange-chain pruned run retaining at most $rL$ live records at every prefix (at most $rL + 1$ including an incoming item) whose reverse-scan output $T_{\mathrm{id}}$ has linearly independent grouped columns and achieves factor $k + \varepsilon$ against every feasible fractional packing $x$ and every grouped-column independent set $O$.
\end{enumerate}
\end{proposition}

\begin{proof}
For part~(1), $\dim_K(B_i) = d_i$ and $\sum_{i \in I} B_i$ is spanned by the concatenated family of $\sum_{i \in I} d_i$ vectors, which is independent exactly when the blocks pack. For parts~(2) and~(3), each $B_i$ is a modular flat of rank $d_i \le k$ (Proposition~\ref{prop:linear-modular}). Theorem~\ref{thm:conj23} gives the unpruned run, and Proposition~\ref{prop:pruned-exists}, Theorem~\ref{thm:pruned} and Corollary~\ref{cor:eps-params} give the pruned run with at most $rL$ and $rL + 1$ live records. Part~(1) and Proposition~\ref{prop:frac-feas} lift every competitor to a feasible packing.
\end{proof}

Replacing the generators of $W_i = \operatorname{span}_K(P_i)$ by an adapted basis leaves feasibility unchanged. The heights of an arbitrary basis of $W_i$ can sum to less than the price of $W_i$. By the counts in the proof of Theorem~\ref{thm:local-criterion}, they sum to the price exactly when some reordering of that basis is adapted, and the algorithm stores an adapted basis in nonincreasing height order. Let $(v_1,v_2,v_3)$ be a basis of $\mathbb{F}_2^3$. For the prefix $P_{\mathrm{pts}} = [(v_1 + v_2, 1), (v_3, 1)]$ alone, $B = \operatorname{span}\{v_1, v_2\}$ has price $1$ while $v_1, v_2$ have height $0$; the adapted basis $(v_1 + v_2, v_1)$ has heights $(1, 0)$.

\section{Extensions to Monotone and General Nonnegative Submodular Objectives}\label{sec:submodular}

Let $f$ be normalized nonnegative submodular, with $\alpha$, $q$ and $C$ as in Section~\ref{sec:main-theorems}. Item $e$ receives the marginal weight $w_e = f(S_e \cup \{e\}) - f(S_e)$, where $S_e$ is the set of live record IDs just before step $e$. A valid run requires each admitted block to be locally modular against the pre-arrival live prefix on every coin path, which holds when every $B_e$ is a modular flat. Items with $w_e \le 0$ are always rejected.

\begin{figure}[htb]
  \centering
  \begin{minipage}[c]{0.565\linewidth}
  \includegraphics[width=\linewidth]{figures/submodular_sharpness.png}
  \end{minipage}\hfill
  \begin{minipage}[c]{0.415\linewidth}
  \caption{(a)~Unpruned factors versus $k$. The $4k$ curve~\cite{chakrabarti2015} assumes normalized nonnegative monotone submodular objectives. Pruning multiplies just our two submodular factors by $C$ at their respective $\alpha$ values. The linear factor changes from $k$ to $\alpha k/(1-\alpha^{-L})$ for $\alpha>1$. (b)~At $\alpha=2$ the rank-$1$ loss $\beta^{-L}$ approaches $q=\alpha^{-L}$ as $\beta\downarrow\alpha$. The $\beta=2.0001$ trace overlaps $q$ at plot scale. The inset shows $1-(\alpha/\beta)^L$.}
  \label{fig:submod}
  \end{minipage}
\end{figure}

\begin{proof}[Proof of Theorems~\ref{thm:submod-monotone} and~\ref{thm:submod-general}]
Fix coins $\omega \in \{0,1\}^n$ ($\omega \equiv 1$ in the monotone case). Write $H$, $R \subseteq H$ and $T \subseteq R$ for the admitted IDs, the final live IDs and the scan output, $N$ for items that passed $w_e > \alpha c_e$ with $\omega_e = 0$, $G = \sum_{e \in H} g_e$ and $W = \sum_{e \in H} \rho(B_e)\,g_e$. Once an ID leaves all tails it cannot return, since newer entries only push its occurrences farther back. Thus $S_e\subseteq H_{<e}$ contains every earlier member of $T$. Diminishing returns and telescoping give
\begin{equation}\label{eq:submod-fH-fT}
  f(H) \;\le\; \sum_{e \in H} w_e \;\le\; \frac{\alpha}{\alpha - 1}\,G,
  \qquad
  f(T) \;\ge\; \sum_{e \in T} w_e \;\ge\; \sum_{e \in R} g_e,
\end{equation}
where $w_e \le \frac{\alpha}{\alpha-1} g_e$ on $H$ since $g_e > (1 - 1/\alpha)w_e$, and the last step is Theorem~\ref{thm:reverse-scan}. Setting weight $0$ on $N$ rejects $N$ ($0 \le \alpha c_e$) without changing $H$, chains or live sets. Without pruning, the path is a valid unpruned run with $R = H$, $W_{\mathrm{del}} = q = 0$ and $C = 1$, so~\eqref{eq:submod-fH-fT} gives $G \le f(T) = C\,f(T)$. With pruning, it is a valid pruned run, so Theorem~\ref{thm:pruned} ($W_{\mathrm{del}} \le q W$) and $\rho(B_e) \ge 1$ give $G - \sum_{e \in R} g_e \le W_{\mathrm{del}} \le \frac{q}{1 - q}(W - W_{\mathrm{del}}) \le \frac{kq}{1 - q}\sum_{e \in R} g_e$, hence $G \le C \sum_{e \in R} g_e \le C\,f(T)$.

Now fix a packing $O$. As $S_e \subseteq H$, submodularity gives $f(H \cup O) - f(H) \le \sum_{e \in O \setminus H} w_e$. By Proposition~\ref{prop:frac-feas}, \eqref{eq:rank-integral} and~\eqref{eq:final-charge}, the final charges satisfy $\sum_{e \in O} z_e \le W$, $z_e \ge c_e$, and $z_e \ge d_e g_e$ on $O \cap H$. For $e \in O \setminus (H \cup N)$, $w_e \le \alpha z_e$, and for $e \in O \cap N$, $w_e \le \alpha z_e + (w_e - \alpha c_e)$. Summing over $O \setminus H$ and subtracting $\alpha \sum_{e \in O \cap H} d_e g_e \le \alpha \sum_{e \in O \cap H} z_e$ gives the pathwise inequality
\begin{equation}\label{eq:submod-pathwise}
  f(H \cup O) \;\le\; f(H) + \alpha W - \alpha \sum_{e \in O \cap H} d_e g_e + \sum_{e \in O \cap N} (w_e - \alpha c_e).
\end{equation}

In the monotone case, $N = \emptyset$, $f(O) \le f(H \cup O)$ and $W \le kG$, so \eqref{eq:submod-fH-fT} and~\eqref{eq:submod-pathwise} give $f(O) \le C(\alpha k + \frac{\alpha}{\alpha-1}) f(T)$.

In the general case, $(1-p)/p = \alpha k$. For $e \in O$, causality makes the event $E_e = \{w_e > \alpha c_e\}$ and $w_e, c_e$ functions of $\omega_0, \dots, \omega_{e-1}$, independent of $\omega_e$. Inside $E_e$, item $e$ enters $N$ or $H$ with conditional probabilities $1 - p$ and $p$, and $w_e - \alpha c_e \le g_e$. Thus $\mathbb{E}\bigl[\mathbf{1}_{e \in N}(w_e - \alpha c_e)\bigr] \le \frac{1 - p}{p}\,\mathbb{E}\bigl[\mathbf{1}_{e \in H}\,g_e\bigr] = \alpha k\,\mathbb{E}\bigl[\mathbf{1}_{e \in H}\,g_e\bigr]$. Summing over $e \in O$ and substituting into~\eqref{eq:submod-pathwise} gives $\mathbb{E}\bigl[f(H \cup O)\bigr] \le \mathbb{E}\bigl[f(H)\bigr] + \alpha\,\mathbb{E}\Bigl[W + \sum_{e \in O \cap H} (k - d_e)\,g_e\Bigr]$. For $e \in H$, $d_e g_e + (k - d_e)g_e\mathbf{1}_{e \in O} \le k g_e$, so $W + \sum_{e \in O \cap H} (k - d_e) g_e \le kG$, and with~\eqref{eq:submod-fH-fT} and $G \le C\,f(T)$, $\mathbb{E}[f(H \cup O)] \le C(\alpha k + \frac{\alpha}{\alpha-1})\mathbb{E}[f(T)]$.

It remains to show $\mathbb{E}[f(H \cup O)] \ge (1 - p) f(O)$, due to Buchbinder, Feldman, Naor, and Schwartz~\cite[Lemma~2.2]{buchbinder2014} reproduced in~\cite[Lemma~13]{garg2021} and~\cite[Lemma~2.2]{levin2021}. Order the items outside $O$ as $u_1, \dots, u_m$ by admission probabilities $p \ge p_1 \ge \dots \ge p_m \ge 0$, set $p_{m+1} = 0$ and $h_j = f(O \cup \{u_1,\dots,u_j\})$. Diminishing returns give $f(H \cup O) \ge h_0 + \sum_{j=1}^m \mathbf{1}_{u_j \in H} (h_j - h_{j-1})$, and Abel summation gives $\mathbb{E}[f(H \cup O)] \ge h_0 + \sum_{j=1}^m p_j (h_j - h_{j-1}) = (1 - p_1) h_0 + \sum_{j=1}^m (p_j - p_{j+1}) h_j \ge (1 - p)\,f(O)$ by $h_j \ge 0$ and $p_j \ge p_{j+1}$, with no independence needed. Dividing by $1 - p$ completes the proof.
\end{proof}

\begin{corollary}[Optimal Monotone Submodular Parameter]\label{cor:submod-mono-opt}
For every integer $k \ge 1$, setting $\alpha = 1 + 1/\sqrt{k} > 1$ achieves $\alpha k + \alpha/(\alpha - 1) = k + 1 + 2\sqrt{k}$, which is the global minimum over all $\alpha' > 1$.
\end{corollary}

\begin{proof}
With $s = \alpha' - 1 > 0$, $\alpha' k + \alpha'/(\alpha' - 1) = k + 1 + 2\sqrt{k} + (\sqrt{ks} - 1/\sqrt{s})^2$, with equality at $s = 1/\sqrt{k}$.
\end{proof}

\begin{corollary}[Optimal General Submodular Parameter]\label{cor:submod-gen-opt}
For every integer $k \ge 1$, setting $\alpha = 1 + \sqrt{k+1}/k > 1$ and $p = 1/(1 + \alpha k)$ achieves $\frac{1}{1-p}(\alpha k + \alpha/(\alpha - 1)) = k + 2 + 2\sqrt{k+1}$, which is the global minimum over all $\alpha' > 1$ with $p' = 1/(1 + \alpha' k)$.
\end{corollary}

\begin{proof}
Since $1/(1-p') = 1 + 1/(\alpha' k)$, with $s = \alpha' - 1$, $(\alpha' k + \alpha'/(\alpha' - 1))/(1 - p') = \alpha' k + 1 + \alpha'/(\alpha' - 1) + 1/(k(\alpha' - 1)) = k + 2 + ks + (k + 1)/(ks)$. By the AM-GM inequality, $ks + (k+1)/(ks) \ge 2\sqrt{k+1}$, with equality at $s = \sqrt{k+1}/k$.
\end{proof}

\section{Exact Finite Cross-Checks and Parameter Tables}\label{sec:compute}

The hermetic script \texttt{compute.py} finds no violation in $\val{total_runs}$ exact rational and binary-vector runs with $\val{total_restrictions}$ retained-subset scans, $\val{total_evictions}$ evictions and $\val{extra_slot_hits}$ arrivals at capacity $rL$. On all $\val{u34_total}$ pairs of a two-level prefix and a nonempty flat in $U_{3,4}$, local modularity and existence of a sequential insertion agree ($\val{u34_ok}$ successes, $\val{u34_fail}$ failures). We reproduce Figure~\ref{fig:hero}(a) on Lemma~1 of~\cite{garg2021}. On the $3$-matroid kernel counterexample~\cite[Proposition~21]{garg2021}, $g(S)=\val{gjs_p21_gain}$ and the guarded scan finds the integral optimum $\{x,b\}$ of weight $\val{gjs_p21_guarded}$. All $\val{f2_triple_streams}$ ordered triples of the $\val{f2_planes}$ planes in $\mathbb{F}_2^3$ with weights in $\{1,2,4\}^3$ give $\val{f2_triple_restrictions}$ scans. Over $\mathbb{F}_2^5$, $\val{random_streams}$ seeded eight-block streams ($\val{random_runs}$ runs, $\val{random_restrictions}$ scans) give $\val{random_evictions}$ evictions and $\val{random_extra_slots}$ peak-slot hits under pruning. We check factor-$k$ sharpness through $k=4$. The six rank-$1$ streams ($L=1,\dots,6$, $\alpha=2$, $\beta=20001/10000=2.0001$) give $\val{rank1_evictions}$ evictions and $\val{rank1_extra_slots}$ peak-slot hits. The discarded fraction stays below $100\%$ of $q$. Its ratio to $q$ is $\val{loss_l1_exact}>\val{loss_l1_pct}\%$ at $L=1$ and exceeds $\val{loss_l6_pct}\%$ at $L=6$. A three-item probe adds $\val{probe_evictions}$ eviction and $\val{probe_extra_slots}$ peak-slot hit. On $\val{submod_instances}$ five-item inputs over $\mathbb{F}_2^5$ ($\val{submod_runs}$ runs, $\val{submod_evictions}$ eviction, $0$ peak-slot hits), monotone coverage and exact directed-cut expectations over all $\val{coin_vectors}$ coin vectors satisfy Theorems~\ref{thm:submod-monotone} and~\ref{thm:submod-general}. Table~\ref{tab:params} lists parameters and factors.

\begin{table}[!htb]\papertablefit{1}
\centering
\caption{Minimal $L$ and upper bounds on $\alpha k/(1-\alpha^{-L})$ at $\alpha=1+\varepsilon/(2k)$ (Corollary~\ref{cor:eps-params}). Optimal unpruned factors from Corollaries~\ref{cor:submod-mono-opt} and~\ref{cor:submod-gen-opt}.}
\label{tab:params}
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$k$ & $\varepsilon$ & Exact $\alpha$ & $L$ & Upper bd.\ $\le$ & & $k$ & Monotone ($C=1$) & General ($C=1$) \\
\midrule
$2$ & $0.5$ & $\val{param_k2e50_alpha}$ & $\val{param_k2e50_L}$ & $\val{param_k2e50_ratio}$ & & $1$ & $4$ & $3+2\sqrt{2} \le \val{submod_gen_k1}$ \\
$2$ & $0.1$ & $\val{param_k2e10_alpha}$ & $\val{param_k2e10_L}$ & $\val{param_k2e10_ratio}$ & & $2$ & $3+2\sqrt{2} \le \val{submod_mono_k2}$ & $4+2\sqrt{3} \le \val{submod_gen_k2}$ \\
$3$ & $0.5$ & $\val{param_k3e50_alpha}$ & $\val{param_k3e50_L}$ & $\val{param_k3e50_ratio}$ & & $3$ & $4+2\sqrt{3} \le \val{submod_mono_k3}$ & $9$ \\
$3$ & $0.1$ & $\val{param_k3e10_alpha}$ & $\val{param_k3e10_L}$ & $\val{param_k3e10_ratio}$ & & $4$ & $9$ & $6+2\sqrt{5} \le \val{submod_gen_k4}$ \\
$4$ & $0.5$ & $\val{param_k4e50_alpha}$ & $\val{param_k4e50_L}$ & $\val{param_k4e50_ratio}$ & & & & \\
$4$ & $0.1$ & $\val{param_k4e10_alpha}$ & $\val{param_k4e10_L}$ & $\val{param_k4e10_ratio}$ & & & & \\
\bottomrule
\end{tabular}
\end{table}

\par\penalty-100\ifdim\pagegoal=\maxdimen\else\ifdim\dimexpr\pagegoal-\pagetotal\relax<8\baselineskip\vfil\break\fi\fi
\section{Scope and Limitations}\label{sec:lean}

\texttt{Modular\penalty5000{}Flat\penalty5000{}Packing} proves $20$ of $20$ statements in pure-kernel Lean~4 (\texttt{v4.35.0}), $10$ core (Theorems~\ref{thm:reverse-scan} to~\ref{thm:submod-general}) and $10$ supporting (results~\ref{prop:frac-feas} to~\ref{cor:submod-gen-opt}). \texttt{comparator.json} pairs \texttt{Challenge.lean} with \texttt{Solution.lean} (Section~\ref{sec:trust-boundary}). Only challenge placeholders use \texttt{sorry}. Proofs use no \texttt{native\_\allowbreak{}decide} or external hypothesis. \texttt{Verify.lean} checks standard axioms for $239$ declarations. \texttt{Sanity.lean} witnesses the $19$ of $20$ statements with binders ($16$ with Prop hypotheses).

Four limits apply. First, admission requires local modularity, automatic for modular flats (Theorem~\ref{thm:local-criterion}). An independence oracle alone gives no direct extension to non-linear matroid parity (Proposition~\ref{prop:u34-boundary}). Second, linear matroid parity requires discarding internally dependent groups (Proposition~\ref{prop:linear-parity-streaming}). Storing a vector in $K^r$ can cost $r$ field entries. Third, Theorem~\ref{thm:pruned} bounds records by $rL$, or $rL+1$ on arrival. With rank and basis-intersection oracles, $O(rL)$ chain pointers and $O(krL+k)$ working slots are implementation estimates outside Lean. Fourth, Theorem~\ref{thm:submod-general} gives an expectation bound under independent $\mathrm{Bernoulli}(p)$ sampling. Theorem~\ref{thm:sharp-k} concerns only the unpruned weighted stack, excluding multi-pass and non-stack methods.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Modular\penalty5000{}Flat\penalty5000{}Packing} ($239$ audited declarations in the sealed snapshot) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $20$ of $20$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 20/20 exact (automated check only). Witness module (Sanity.lean via ModularFlatPacking/receipt.json): 19 of 19 selected theorem binder-inhabitation checks, using 16 distinct witness declarations, checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($70$ definitions, $22$ supporting lemmas, $20$ theorem signatures), $19$ of $19$ selected theorem binder-inhabitation checks, using $16$ distinct witness declarations, checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-2102-04348-semi-streaming-algorithms-for-s-synthesis}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:reverse-scan}: Reverse-Scan Guarantee & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}reverse\penalty1000{}Scan\_\allowbreak{}guarantees} \\
Theorem~\ref{thm:unpruned}: Unpruned Fractional Bound & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}unpruned\_\allowbreak{}fractional\_\allowbreak{}approximation} \\
Theorem~\ref{thm:conj23}: Modular-Flat Existence and Factor $k$ & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}conjecture23\_\allowbreak{}fractional\_\allowbreak{}bound} \\
Theorem~\ref{thm:gjs-alg2-equiv}: Algorithm~2 Stack Equivalence and Conjecture~23 & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}gjs\penalty1000{}Alg2\_\allowbreak{}stack\_\allowbreak{}equivalence\_\allowbreak{}and\_\allowbreak{}conjecture23} \\
Theorem~\ref{thm:sharp-k}: Sharpness of Factor $k$ & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}factor\_\allowbreak{}k\_\allowbreak{}sharp\_\allowbreak{}linear\_\allowbreak{}blocks} \\
Theorem~\ref{thm:pruned}: Bounded-Memory Exchange-Chain Pruning & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}pruned\_\allowbreak{}fractional\_\allowbreak{}approximation} \\
Theorem~\ref{thm:mass-loss-sharp}: Sharpness of Discarded Mass Coefficient & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}pruning\_\allowbreak{}mass\_\allowbreak{}loss\_\allowbreak{}sharp} \\
Theorem~\ref{thm:local-criterion}: Exact Local Modularity Criterion & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}local\_\allowbreak{}modularity\_\allowbreak{}criterion} \\
Theorem~\ref{thm:submod-monotone}: Monotone Submodular Streaming Bound & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}submodular\_\allowbreak{}monotone\_\allowbreak{}approximation} \\
Theorem~\ref{thm:submod-general}: General Nonnegative Submodular Streaming Bound & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}submodular\_\allowbreak{}general\_\allowbreak{}approximation} \\
Proposition~\ref{prop:frac-feas}: Fractional Benchmark Feasibility & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}Finite\penalty1000{}Rank\penalty1000{}Matroid.\allowbreak{}packing\_\allowbreak{}indicator\_\allowbreak{}is\penalty1000{}Fractional\penalty1000{}Packing} \\
Lemma~\ref{lem:adapted-basis}: Existence of Adapted Bases & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}Finite\penalty1000{}Rank\penalty1000{}Matroid.\allowbreak{}exists\_\allowbreak{}adapted\_\allowbreak{}basis} \\
Proposition~\ref{prop:u34-boundary}: Non-Modular Boundary in $U_{3,4}$ & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}uniform\_\allowbreak{}3\_\allowbreak{}4\_\allowbreak{}nonmodular\_\allowbreak{}boundary} \\
Proposition~\ref{prop:pruned-exists}: Existence of Pruned Runs & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}exists\_\allowbreak{}pruned\penalty1000{}Run} \\
Corollary~\ref{cor:eps-params}: Parameters for Factor $k + \varepsilon$ & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}epsilon\_\allowbreak{}approximation\_\allowbreak{}parameters} \\
Corollary~\ref{cor:k-matroid}: Direct-Sum $k$-Matroid Intersection Reduction & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}k\penalty1000{}Matroid\penalty1000{}Intersection\_\allowbreak{}conjecture23} \\
Proposition~\ref{prop:linear-modular}: Modularity of Linear Subspaces & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}linear\penalty1000{}Subspace\penalty1000{}Matroid\_\allowbreak{}submodule\_\allowbreak{}is\penalty1000{}Modular\penalty1000{}Flat} \\
Proposition~\ref{prop:linear-parity-streaming}: Grouped-Column Linear Matroid Parity Correspondence and Streaming Bounds & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}linear\penalty1000{}Matroid\penalty1000{}Parity\_\allowbreak{}grouped\_\allowbreak{}columns\_\allowbreak{}streaming} \\
Corollary~\ref{cor:submod-mono-opt}: Optimal Monotone Submodular Parameter & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}monotone\_\allowbreak{}submodular\_\allowbreak{}optimal\_\allowbreak{}alpha} \\*
Corollary~\ref{cor:submod-gen-opt}: Optimal General Submodular Parameter & Lean Kernel & \texttt{Modular\penalty1000{}Flat\penalty1000{}Packing.\allowbreak{}general\_\allowbreak{}submodular\_\allowbreak{}optimal\_\allowbreak{}alpha} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}
All Lean~4 proof files (\texttt{Modular\penalty5000{}Flat\penalty5000{}Packing}), the hermetic verification script (\texttt{compute.py}), figure-generation code, and verification receipts are archived at \url{https://mathdiscoveries.org/results/arxiv-2102-04348-semi-streaming-algorithms-for-s-synthesis}. This manuscript, its proofs, and its Lean~4 formalization were generated and checked by AI systems under human direction. No human mathematician has yet refereed the proof.

\end{document}